\documentclass[11pt,a4paper]{article}
\ifdefined\pdfcompresslevel\pdfcompresslevel=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=25mm,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!48!black,citecolor=blue!48!black,
  urlcolor=blue!48!black,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Thirty illuminating directions for centrally symmetric convex bodies in dimension four},
  pdfauthor={Chucheng Xiang},pdfsubject={Convex geometry; Hadwiger's covering problem}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\intr}{\operatorname{int}}
\newcommand{\ri}{\operatorname{relint}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\cE}{\mathcal E}
\newcommand{\cD}{\mathcal D}
\newcommand{\cR}{\mathcal R}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\lo}[1]{\underline{#1}}
\newcommand{\hi}[1]{\overline{#1}}
\newcommand{\D}{\Delta}
\newcommand{\eps}{\varepsilon}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\allowdisplaybreaks[2]
\title{\bfseries Thirty illuminating directions for centrally symmetric convex bodies in dimension four}
\author{Chucheng Xiang\thanks{\href{mailto:xcc2020@mail.ustc.edu.cn}{xcc2020@mail.ustc.edu.cn}
  \quad ORCID: \href{https://orcid.org/0009-0000-3310-5528}{0009-0000-3310-5528}.}}
\date{December 13, 2026}
\begin{document}
\maketitle
\begin{abstract}
Every centrally symmetric convex body in four dimensions can be illuminated
by fifteen pairs of opposite directions. Equivalently, it can be covered by
fifteen opposite pairs of translates of a single smaller homothet. Starting from the edge
midpoints of a circumscribed cube, we arrange the face contacts before
deleting one opposite pair. A weighted extremum on the polar selects the
pair and constrains the supporting normals that could block the remaining
directions. Two regimes admit analytic proofs. In the third, a
computer-assisted exclusion uses determinant inequalities, exact integer
polygon intersections and directed interval bounds on linear programs.
We give the reduction, the verification predicates and the results of two
compiler runs.
\end{abstract}

\section{Introduction}
For a compact convex set $K\subset\R^4$ with nonempty interior, a direction
$-d$, $d\ne0$, illuminates $x\in\partial K$ if $x-td\in\intr K$ for some
$t>0$. We call $d$ the \emph{label}; it points outwards. Write $I(K)$ for
the least size of a family illuminating the whole boundary and $H_4^s$ for
its supremum over centrally symmetric $K$. The cube needs sixteen
directions: each vertex prescribes four strict signs. Hadwiger's conjecture
predicts that sixteen suffice even without symmetry.

\begin{theorem}\label{thm:main}
Every centrally symmetric four-dimensional convex body $K$ satisfies
\[
                     I(K)\le 30 .
\]
The directions can be taken in at most fifteen opposite pairs. In particular
$16\le H_4^s\le30$.
\end{theorem}

Theorem~1.1 of Arman, Bondarenko and Prymak~\cite{ABP} gives $72$.
Preprints by Pieck~\cite{Pieck} and Pullagurla~\cite{Pull} give $60$ and
$46$, respectively. Prymak's Theorem~1~\cite{Pry} gives $32$ by using the
edges of the four-cube. This is the construction we refine. Peng and
Wu~\cite{PW} give $30$, $28$ and $26$ under additional hypotheses, leaving
the unrestricted $30$ open in their version~3. Their height is a maximum
of a \emph{four}-coordinate sum; our witness uses three coordinates and
need not even maximize that sum. Central symmetry here does not entail
invariance under the individual coordinate reflections.

\paragraph{Covering formulation.}
Translate the centre to zero. Illumination by finitely many labels gives
an open cover of the boundary by neighborhoods with fixed positive steps.
Take a finite subcover; by convexity every smaller positive step works
on the same neighborhoods intersected with $K$. The remaining compact
subset of $\intr K$ also stays inside under sufficiently small displacements.
Thus the translates $td+\intr K$ cover $K$ for a common $t>0$.
The minimum over the labels of the continuous gauges $\norm{x-td}_K$
has maximum $<1$ on $K$. Choose a common ratio $\rho\in(0,1)$ above that
maximum. Conversely, if $x\in\partial K$ belongs to $b+\rho K$, then
$b\ne0$ and $x-b\in\intr K$; the same implication holds for $b+\intr K$.
This proves the equivalence, including opposite pairs. It also makes
affine invariance clear.

\paragraph{Proof plan.}
Sections~\ref{sec:position}--\ref{sec:domain} reduce the problem to ruling
out simultaneous blocking away from exceptional points. The choice of a
deleted pair comes \emph{after} the preparation of the face centres.
Section~\ref{sec:analytic} gives two purely analytic exclusions.
Sections~\ref{sec:weighted}--\ref{sec:run} prove and evaluate the third
exclusion. Section~\ref{sec:tilt} completes the proof by perturbing seven
pairs. The numerical part uses the accompanying source; the printed
counts alone are not a certificate of the inequalities.

\section{Position and face contacts}\label{sec:position}
Put $P=K^\circ=\{v:v\cdot x\le1\ \forall x\in K\}$, $Q=[-1,1]^4$,
and $B_1=\{x:\norm{x}_1\le1\}$. Coordinates are indexed by $0,1,2,3$.
For any $x\in\R^4$, say $d$ \emph{covers} $x$ if
$x\in\intr K+(0,\infty)d$.

\begin{lemma}[Blocking]\label{lem:block}
Failure of coverage by $d$ is equivalent to the existence of $v\in P$ with
\begin{equation}\label{eq:block}
                v\cdot x\ge1,\qquad v\cdot d\le0 .
\end{equation}
At $x\in\partial K$ the first inequality is an equality.
\end{lemma}
\begin{proof}
Separate $x$ from the open convex shadow $\intr K+(0,\infty)d$.
A separating functional bounded above on the shadow must have nonpositive
value on $d$; its supremum is its support value on $K$, positive since
$0\in\intr K$. Divide by this value. Conversely \eqref{eq:block} rules
out every positive step.
\end{proof}
In particular, for a fixed family $\cD$ failure somewhere on the boundary
means
\begin{equation}\label{eq:quantifier}
\exists x\in\partial K\quad\exists(v_d)_{d\in\cD}\in P^{\cD}\quad
\forall d\in\cD:\quad v_d\cdot x=1,\quad v_d\cdot d\le0.
\end{equation}
The normals may differ but all belong to the \emph{same} polar. To refute
this tuple it suffices to use a subset of the labels. The winning label at
each point must work for all supports there, not just one.

\begin{lemma}[Optimal frame]\label{lem:frame}
There is a position with $B_1\subset K\subset Q$, all minors of matrices
of polar rows of modulus at most one, and
$e_i\in\ri F_i$, where $F_i=\{v\in P:v_i=1\}$. No polar row has two
coordinates of modulus one. In particular $B_1\setminus\{\pm e_i:0\le i<4\}
\subset\intr K$.
\end{lemma}
\begin{proof}
Maximize the absolute determinant of four columns in $P$. Compactness
and nonempty interior give a positive attained maximum. Use this frame as
the dual basis, with the inverse transpose change on the primal. This is
also the minimum-volume circumscribed parallelotope position, since its
volume before the change is $16/|\det|$. Now $\pm e_i\in P$ and the
maximum is one. Complete smaller minors with coordinate columns to obtain
the same bound, including $|v_i|\le1$; polarity gives the inclusions.

To arrange relative interiors, replace column $e_i$ by
$e_i+t(w-e_i)$ for $w\in\ri F_i$ and $0<t<1$. The change of basis matrix
$S_t=I+t(w-e_i)e_i^T$ has determinant one and $S_t^{-1}=S_{-t}$.
In the new dual coordinates $P$ becomes $S_{-t}P$ and $K$ becomes $S_t^T K$.
The new $i$-face has the desired property since the replacement lies in
$\ri F_i$. For $j\ne i$ the new coordinate in old variables is
$v_j-tw_jv_i$, a strict convex combination of $v_j$ and $v_j-w_jv_i$,
both bounded by one by optimality at the endpoints. Its equality face is
therefore the intersection of the two equality faces. It contains $e_j$;
if $e_j\in\ri F_j$, the second equality holds throughout $F_j$.
Thus four successive changes suffice.

If $v_i=1$ and $|v_j|=1$ for $j\ne i$, extend the segment from $v$ through
$e_i$ a little within $F_i$. The two rows $v,e_i+\eta(e_i-v)$ give a
minor of modulus $1+\eta$. Central symmetry covers the other sign.
Equality $v\cdot x=1$ on $B_1$ now requires $x$ to be a coordinate vertex.
\end{proof}

Let $\cE$ be the $32$ edge midpoints of $Q$, the sign vectors with one
zero and three nonzero entries. Facet centres are $\pm e_i$; square centres
are $\pm e_i\pm e_j$, $i\ne j$. Some square centres may be outside $K$.

\begin{lemma}[The 24 incidences]\label{lem:centres}
The position of Lemma~\ref{lem:frame} can be chosen so that for each
square centre $f$ modulo sign and each complementary coordinate $k$,
one of $f\pm e_k$ covers $f$ and one of $e_k\pm f$ covers $e_k$.
Consequently deleting any one antipodal pair from $\cE$ preserves coverage
of every square and facet centre.
\end{lemma}
\begin{proof}
On $F_k$ the range of every other coordinate has width at most one by
a two-row minor. Thus $g(v)=f\cdot v$ has width at most two.
If neither square label works, \eqref{eq:block} gives rows with
$g(v)\ge1$ and $\pm v_k\le-g(v)$, so $g(v)=1$ and $v_k=\mp1$.
Negate the row with $v_k=-1$. If neither facet label works, the two
rows in $F_k$ already have $g$-values at least $1$ and at most $-1$.
Either failure forces $g(F_k)=[-1,1]$.

Choose $w\in\ri F_k$ with $g(w)>0$ and use the preceding shear at $k$.
The range on the new $k$-face shifts by $-t g(w)$, so its maximum is
strictly below one. This secures both $f-e_k$ at $f$ and $e_k-f$ at $e_k$.
All previously chosen positive-step witnesses persist for small enough
$t$ by continuity of the inverse transformation and openness of $\intr K$.
Process the $12\cdot2$ incidences in turn. Negating the centre negates
its witnesses. Each square has witnesses on two different coordinate
triples; for each facet there are three different triples. A single
antipodal deletion cannot remove them all.
\end{proof}

\begin{remark}[Why the extra preparation is needed]\label{rem:counter}
Take the symmetric convex hull of the coordinate vectors and the rows
\[
 (\tfrac12,\tfrac12,1,0),\quad(-\tfrac14,-\tfrac14,1,0),\quad
 (\tfrac12,\tfrac12,0,1),\quad(\tfrac12,\tfrac12,0,-1)
\]
as $P$. The special rows have identical first two columns, and rank
at most three. Their two-row minors have modulus at most one and a
nonzero three-row minor has modulus $3/4$ or $1$, by expansion in the
last two columns. Thus the frame is optimal. The nontrivial coordinate
faces are segments with the corresponding coordinate vector in relative
interior. Yet $f=(1,1,0,0)$ has just one covering edge, $(1,1,1,0)$:
the first two coordinate supports force both signs, the first special row
blocks $f-e_2$, and the last two block $f\pm e_3$, respectively in reverse
order. Every active row is strictly positive on $f+e_2$. This unique label
maximizes the polar support among edge labels. In particular the sum of
$f+e_3$ and $f-e_3$ is $2f$ although both fail; a separate choice for each
normal is not enough.
\end{remark}

\section{Selecting one pair and locating the obstruction}\label{sec:domain}
Let $\ell(v)$ be the sum of the three largest coordinate moduli of $v$,
and $t(v)$ the third largest. Both are continuous order-statistic
expressions. Put $L_*=\max_P\ell$. If $L_*<3/2$, then
$\norm{v}_1\le4\ell(v)/3<2$. For $x\in\partial K$ take any sign vector
$d$ matching its nonzero entries. For every supporting $v\in P$,
\[
 v\cdot d\ge 1-\sum_i |v_i|(1-|x_i|)\ge2-\norm v_1>0.
\]
Thus all sixteen signs suffice. Henceforth $L_*\ge3/2$.

Set
\[
 \tau=\operatorname{binary64}(0.12)
      =\frac{1080863910568919}{9007199254740992}.
\]
On $[\tau,1]$ let $w$ be the right-continuous staircase with the following
left endpoints and values, extended to $w(1)=1$:
\[
\begin{array}{c|ccccccc}
 \text{left endpoint}&\tau&3/16&1/4&5/16&3/8&7/16&1/2\\ \hline
 w&2/8&3/8&4/8&5/8&6/8&7/8&8/8 .
\end{array}
\]
Choose $u\in P$ as follows, and put $L=\ell(u)$.
\begin{description}
\item[Regime 1.] If $3/2\le L_*\le2$, take a global maximizer of $\ell$.
\item[Regime 2B.] If $L_*>2$ but no row with $t\ge\tau$ has $\ell>2$,
take a global maximizer of $\ell$. Each row with $\ell>2$ has two moduli
$>1-\tau$ with sum $>2-\tau$, and the other two $<\tau$.
\item[Regime 2A.] Otherwise maximize $(\ell-2)w(t)$ on the closed set
$P\cap\{\ell\ge2,\ t\ge\tau\}$. The upward jumps and right continuity give
upper semicontinuity of $w$; multiplication by the continuous nonnegative
factor preserves it. This compact set has a point of positive score, so a
positive maximum is attained.
\end{description}
Use a signed permutation of the frame, not an assumed symmetry of $K$, to
make $1\ge u_0\ge u_1\ge u_2\ge u_3\ge0$. Lemma~\ref{lem:centres} persists.
Use the thirty labels
\[
       \cD=\cE\setminus\{\pm(1,1,1,0)\},\qquad L=u_0+u_1+u_2 .
\]
In Regime 2A put $\D=L-2>0$. For $t(v)$ in a bin $[l,h]$ of the staircase,
\begin{equation}\label{eq:bins}
 e_v=(\ell(v)-2)_+\le\min\{h,\D w(u_2)/w(l)\}.
\end{equation}
Indeed $e_v\le t(v)$ and $w(t(v))\ge w(l)$. Use $e_v\le\tau$ below
eligibility. Counting endpoints in both bins only weakens the bounds.
The uniform cap on $\ell$ is two plus the \emph{maximum} of the bin bounds,
including the low bin; $L$ itself is not a global cap in 2A.

\begin{lemma}[Retained domain]\label{lem:retained}
Let $x\in\partial K$ be neither a cube vertex nor a centre already treated.
If $\cD$ fails to cover $x$, then after central inversion if needed we have
\begin{equation}\label{eq:retained}
 \cR:\quad x\in[0,1]^3\times[-1,1],\quad
 r=|x_3|\le a\le b\le c,\quad c+a-r\ge1,\quad u\cdot x\le1,
\end{equation}
where $a,b,c$ are the sorted values of $x_0,x_1,x_2$. This sorting does
not reorder the witness.
\end{lemma}
\begin{proof}
As in~\cite{Pry}, sort all four absolute coordinates as
$\alpha\ge\beta\ge\gamma\ge\delta$. For $\beta>0$ subtract $\beta$ times
the signed edge on the first three in this order. The residual has
one-norm $\alpha-\gamma+\delta\le1$. A coordinate-vertex residual requires
$\beta=1,\gamma=\delta=0$ or $\delta=1$, a square centre or a cube vertex.
If $\beta=0$ a boundary point must be a facet centre. Lemma~\ref{lem:frame}
therefore works unless the edge was deleted. Central inversion then gives
the first sign and order conditions of \eqref{eq:retained}. Omit the
coordinate $a$ instead, using the sign of $x_3$ (either sign at zero).
The step $b>0$ leaves norm $c+a-r$. Retain equality as well as larger
values. The last constraint is polarity.
\end{proof}

\paragraph{Notation for the rest of the proof.}
For distinct indices $k,i,j$ from $\{0,1,2\}$ write
$c=x_k,\ b=x_i,\ a=x_j,\ U=u_k$. Unless specified, these letters are
sorted as in \eqref{eq:retained}; some computational tests use other
orders, always with $a,b\ge r$. For the label $e_k+e_i-\sigma e_3$,
$\sigma=\pm1$, write
\[
 p=v_k,\quad q=v_i=-m,\quad n=v_j,\quad y=\sigma v_3,\quad z=\sigma x_3,
 \qquad Y=\max(0,y).
\]
Call $z=-r$ favourable and $z=r$ opposite, breaking a tie arbitrarily.
Equations \eqref{eq:quantifier} imply
\begin{equation}\label{eq:common}
 1=cp-bm+an+zy,\qquad m\ge p-y,\qquad
 1\le(c-b)p+(b+z)y+an .
\end{equation}
With $\ell(v)\le C$, use $n\le C-p-|y|$ and $n\le C-2p+Y$.
Since $b+z\ge0$, replacing $y<0$ by zero in the last inequality of
\eqref{eq:common} is safe, giving
\begin{align}
 1&\le Ca+(c-b-a)p+(b-a+z)Y=:I_1,\label{eq:I1}\\
 1&\le Ca+(c-b-2a)p+(b+a+z)Y=:I_2.\label{eq:I2}
\end{align}
Opposite signs give $|py'+yp'|\le1$ by a minor; one may substitute
$Y,Y'$ here only after establishing the actual signs.

For sorted $a,b,c$, put $s=c-b,\ d=b-a,\ h=1-a-b,\ \gamma=1-c$.
Bounding the coefficient of $a$ by one in $u\cdot x$ gives
\begin{equation}\label{eq:support}
 h\ge b(L-2)+Us-u_3r,\qquad s-r\ge h .
\end{equation}
In fact $u\cdot x=Lb+Us-u_jd+u_3x_3$. In both regimes with $L>2$ write
$\D=L-2$. For $b>0$ we have
\begin{equation}\label{eq:h}
 (1-U)h\ge b\D>0,\qquad h>0,\qquad
 h\ge b\D+U(s-r)\ge\D(c-r),
\end{equation}
because $U\ge u_2\ge\D$. The case $b=0$ reduces to a facet centre.

\section{Two analytic exclusions}\label{sec:analytic}
We now rule out \eqref{eq:quantifier} on the retained domain in Regimes
1 and 2B, without using any numerical subdivisions. In this section
$a\le b\le c$, $b>0$; cube vertices and face centres are excluded.

\begin{lemma}[Six vertices]\label{lem:six}
In Regime 1 the tuple is impossible. In Regime 2B the tuple requires a
favourable blocker with $\ell>2$ on the $c,b$ coordinates, allowing
either choice of the transverse coordinate or sign in a tie.
\end{lemma}
\begin{proof}
Consider a favourable blocker with cap $C=L$ in Regime 1 and $C=2$
in Regime 2B. We call such a blocker good. For an upper bound only,
exchange $p,q$ if necessary so that $p\ge q$; $cp+bq$ can only increase.
Write $Z=p+q\le y$. If $Z\le0$, then
\[
              1\le a+sp+(b-r)Z\le a+c-b\le1 .
\]
Equality requires $a=b>0,c=1$, and if $s>0$ both $p=n=1$, impossible.
If $s=0$ then $a=b=c=1$; $1\ge L-u_3r\ge L(1-r/3)$ forces a cube vertex.
This also shows $a<1$ below.

Thus $0<Z\le\min(2p,C/2)$, since $Z+y\le C$. The caps on
$(p,y,n)$ and $(p,q,n)$ imply
\[
 1\le F(p,Z):=sp+(b-r)Z+a\min(1,C-p-Z,C-2p+Z).
\]
Increasing $Z<p/2$ to $p/2$ cannot decrease $F$ and respects the
relaxed constraints $0\le p\le1$, $0\le Z\le\min(2p,C/2)$.
It need not preserve $Z\le y$ for the original row: we are maximizing an
upper bound. For $p/2\le Z\le\min(2p,C/2)$ and $0\le p\le1$ the two
pieces of $F$ meet at $p+Z=D:=C-1$. Intersecting the boundary lines
gives the following complete list of vertices, with possible coincidences.
Here $\eps=2-C$.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
 & $(p,Z)$ & $F$\\
\midrule
1 & $(0,0)$ & $a$\\
2 & $(D/3,2D/3)$ & $a+D(c+b-2r)/3$\\
3 & $(2D/3,D/3)$ & $a+D(2c-b-r)/3$\\
4 & $(1,1/2)$ & $c-(d+r)/2-a\eps$\\
5 & $(1,C/2)$ & $c-Cr/2-(a+b)\eps/2$\\
6 & $(C/4,C/2)$ & $C(a+b+c-2r)/4$\\
\bottomrule
\end{tabular}
\end{center}
In Regime 1, three times the deficits $1-F$ at vertices 2 and 3 are at
least, respectively,
\begin{align*}
 &d+\eps(1-b)+D\gamma+2Us+2(D-u_3)r,\\
 &2d+2\eps(1-b)+2D\gamma+Us+(D-u_3)r .
\end{align*}
Indeed subtraction leaves twice and once $h+b\eps-Us+u_3r$,
nonnegative by \eqref{eq:support}. Since $D\ge C/3\ge u_3$, equality
requires $c=1$, $a=b$ and either $b=1$ or $C=2,\ U=0$.
The former forces a vertex and the latter two unit moduli in $u$.
In Regime 2B with $C=2$, the two tripled deficits are
$2h+d+\gamma+2r$ and $h+2d+2\gamma+r$, both positive.
At vertex 6 in Regime 1,
\[
 a+b+c-2r\le 2+b\eps-\gamma-Us-(2-u_3)r .
\]
Since $C(2+\eps)=4-\eps^2$, equality at one would require $C=2$,
$c=1$, $r=0$, $Us=0$. Again $U=0$ is impossible, and $b=c=1$
forces $a=0$ by \eqref{eq:support}, a square centre.
In 2B, $h>0$ suffices for strictness.

Only vertices 4 and 5 remain. Equality requires $C=2,c=1,r=0$.
If $d>0$, vertex 5 alone can give equality and forces $p=y=1$.
If $d=0$, we have $a=b>0$ and all maximizers have $p=1,\ Z\ge1/2$
(the increase below $p/2$ is strict since $b>0,r=0$).
The orientation must be the original one since $c>b$.
Both choices of transverse coordinate and both signs are now favourable.
If all four blockers are good, opposite minors force every $y=1/2$,
so $Z=1/2$, $q=-1/2$, $n=1/2$ by \eqref{eq:common}.
The two transverse choices give rows $(-1/2,1/2,1)$ and
$(1/2,-1/2,1)$ on $(i,j,k)$. Their minor with $u$ has modulus
$L-U>1$, since $1\ge U+a(L-U)$ excludes $U=1$.
This proves both assertions.
\end{proof}

\begin{proposition}\label{prop:2b}
In Regime 2B simultaneous blocking is impossible.
\end{proposition}
\begin{proof}
Call a row exceptional if $\ell>2$. Its two large moduli exceed
$1-\tau$; the others are $<\tau$. Choose a favourable exception as in
Lemma~\ref{lem:six}. Denote its $p,y$ by $Q,Y_f$ (here $Y_f$ is signed).
We first show $Q,Y_f>1-\tau$.

By \eqref{eq:common}, $1\le a+sQ+(b-r)Y_f$, so $Q>0$ as $h>0$.
If $Q\le\tau$ and $q\le\tau$, then
$1\le a+(c-r)Q+(b-r)q\le1/2+2\tau$, impossible.
If $Q\le\tau$ and $q>\tau$, then $q,Y_f>1-\tau$, $n\le\tau$ and
$Q\le1-q$. Thus $1\le b+\tau(s+a)<1$, since $s\le1-b$ and $a<1-b$.
If $Q>1-\tau$ but $Y_f\le\tau$, the bound $q\le Y_f-Q<-\tau$
forces $q<-(1-\tau)$, $|n|,|Y_f|<\tau$. This would give
$1\le c-(1-\tau)b+\tau(a+r)<1$. The claim follows, as does
\begin{equation}\label{eq:r2B}
            1\le a\tau+sQ+(b-r)Y_f\le a\tau+c-r,
            \qquad \gamma+r\le a\tau .
\end{equation}

An exceptional opposite row must likewise have both entries positive
and large. Indeed $p<-(1-\tau)$ gives at most $a+b+r-(1-\tau)c<1$.
For $|p|\le\tau$ and $q\le\tau$ use $a+2\tau+r<1$.
For $|p|\le\tau$ and $q>\tau$, $y\ge p+q>1-2\tau>\tau$ and
$p\le1-q$ give at most $b+\tau(s+a)+r<1$ by \eqref{eq:r2B}.
The large-positive-$p$, small-$y$ argument is unchanged.
Two such exceptions contradict the opposite minor since
$2(1-\tau)^2>1$. The opposite row is therefore good.

For that row $y>0$: otherwise $1\le a+sp\le1$ would force
$a=b>0,c=1,p=n=1$. Put $J=pY_f+yQ$. If $p<0$, support gives
$p\ge-r/c$ and $y\ge(1-a)/(b+r)\ge1/(1+\tau)$; hence $J>0$
also in this case by \eqref{eq:r2B}. Apply \eqref{eq:I1} with caps
$2+\D$ and $2$ to the two rows. Rearranging gives
\begin{align*}
 \gamma Q+h(1-Q)+d(1-Y_f)+rY_f&\le a\D,\\
 \gamma p+h(1-p)+d(1-y)&\le ry .
\end{align*}
Multiply by $y,Y_f$, respectively, and add. Dropping nonnegative terms,
\[
 \gamma J+h(Y_f+y-J)\le a\D y,\qquad
 J\ge Y_f+(1-R)y,\qquad R=\frac{a}{c-r}<0.533 ,
\]
by \eqref{eq:h} and $c-r\ge1-a\tau$, $a<1/2$. The minor $J\le1$
would give $y<0.258$ and, since $J\le pY_f+y$,
$p\ge1-Ry/Y_f>0.843$. But \eqref{eq:I2} for the good row gives
\[
       (a+b+r)y\ge ap+h(1-p)+d+\gamma p .
\]
Here $ap+d\ge bp$ and $a+b+r\le(2+\tau)b$, so $y\ge p/(2+\tau)>0.39$,
also when $a=0$. This contradiction completes the proof.
\end{proof}

\section{The weighted regime: signs and neighborhoods}\label{sec:weighted}
For the remainder of the exclusion we are in Regime 2A. We give the
mathematical tests used by \code{certify_H4s_le_30.cpp}. The labels 3D,
3G, 4A, 5E and so forth below correspond to comments identifying tests
in that source. Write $\lo t,\hi t$ for interval endpoints. All bounds
used for rejection are taken in the weaker direction. In particular
\code{Caps} uses $\hi L$ and the bin containing $\hi u_2$ for the score
in \eqref{eq:bins}; $C$ denotes a valid cap, usually the largest of
the resulting eight caps. Increasing $C$ relaxes a triple constraint.
The same uniform bound is used for the generic linear programs and
minor tests, not the selected value $L$.

\subsection{Dominance and the paired test 5E}\label{sec:5e}
\begin{lemma}\label{lem:dominance}
For any polar row and any primary coefficient $U$ among $u_0,u_1,u_2$,
\begin{equation}\label{eq:dominance}
              e_v\le u_2\le U,\qquad e_v^2\le\max(\tau^2,\D).
\end{equation}
In the sorted order, if a favourable blocker on $c,b$ exists, then
$c>a+b$. Suppose further that $d>0$ and either $d>r$ or $2d>D+r$,
where $D$ is any upper bound on $a(C-2)$. Under simultaneous blocking,
\[
             d>r,\qquad \gamma+r\le ae_f\le D,\qquad p_o>0 ,
\]
where $e_f$ is the favourable excess and $p_o$ the opposite primary.
\end{lemma}
\begin{proof}
Use $e_v\le t(v)$ when $t(v)<u_2$, and the weighted ordering otherwise,
since $\D\le u_2$. Also $w(t)\ge t$ on the eligible range, so for
positive eligible excess $e_v^2\le e_v w(t(v))\le\D$.

Suppose $s\le a$. By \eqref{eq:common} and $s\le b$,
\[
 h\le sp-b(1-y)-ry-a(1-n)\le(s-r)y .
\]
By \eqref{eq:h}, $s-r\ge h>0$ and $y>U$. Yet
$p\le e_v+(1-n)+(1-y)$ by a triple bound. The same right side before
the last inequality is at most
\[
 se_v+(s-a)(1-n)+(s-b)(1-y)-ry\le U(s-r),
\]
contradicting \eqref{eq:h}. Thus $s>a$.

The favourable primary is positive by $h>0$ and \eqref{eq:common}.
If $d\le r$ then $2d>D+r$, hence $d>D$. For fixed $0\le p\le1$,
$\min(I_1,I_2)$ with $z=-r$ is maximized at $Y=p/2$:
the slopes on the two sides are $b+a-r\ge0$ and $d-r\le0$.
The endpoint values at $p=0,1$ are bounded by $2a+D<a+b<1$ and
$c+D-(d+r)/2<1$. This proves $d>r$. Now both coefficients of $p,Y$
in \eqref{eq:I1} are positive. At $p=Y=1$, with the actual cap $2+e_f$,
we get $\gamma+r\le ae_f$.

If $p_o\le0$, the contribution of the other three coordinates is at
most $a+b+r e_o$: use $(a-r)n+(b-r)q+r(n+q+|y|)$.
Thus $h\le r e_o\le a\max(\tau^2,\D)$ by \eqref{eq:dominance}.
But $h\ge b\D+U(s-r)>a\D$. If $\D<\tau^2$, then $r\le a\tau$ and
$U(s-r)\ge\tau(s-r)>a\tau^2$ since $s>a$ and $\tau<1/2$.
This also handles $a=0$ and proves the remaining sign.
\end{proof}

The point of the lemma is that $c\ge a+b$ alone would not justify all
the signs in a paired test. In 5E the interval guards imply the hypotheses
of the lemma. For a real tuple the branch \code{pure_caseB} is impossible:
it would require $r>D$ or $\gamma+r>D$. Use $r_A=\min(\hi r,D)$.
Writing $T=c-a-b$, \eqref{eq:I1} gives
\begin{equation}\label{eq:paired}
 T(1-p)+(d+z)(1-Y)\le D-\gamma+z,\qquad z=-r,\ r .
\end{equation}
When $\lo d>r_A$ this bounds each deficit separately.
For $E=D-\gamma<d$, $(E-r)/(d-r)$ decreases in $r$ and
$(E+r)/(d+r)$ increases. Hence one may use $\lo r$ or zero in the
first quotient and $r_A$ in the second, taking endpoint bounds for
$E,d$. If $E\ge d$ the corresponding lower bound for $Y$ is nonpositive
and follows from $Y\ge0$. A weaker favourable quotient is
$D/(\lo d-r_A)$. Division by $\lo T$ is used only if positive;
otherwise use the proved sign of $p$. A sharper lower endpoint for
$h$ comes from
\[
 h\ge(1-u_i)(c-b)+(1-u_j)(c-a)+u_3x_3 ,
\]
by expanding $u\cdot x\le1$ and dropping $c\D$.

Two refinements are useful. First, $n\le C-q-|y|$ and $q\le y-p$
give, for $y\ge0$,
\begin{equation}\label{eq:alternate}
            1\le Ca+(s+a)p+(b-2a+z)Y .
\end{equation}
For $y<0$, discard $-|y|$ and use $b-a+z\ge0$ to get the same
relaxation at $Y=0$. This is \code{calc_v2_alt}. When the last
coefficient is nonnegative, cancellation at $Y=1$ yields
$p\ge(1-b-r-D)/(c-b+a)$. For $c+a\ge1$ that quotient is
nonincreasing in $b$, justifying use of the same upper endpoint twice.
Otherwise interval division suffices. Second, \eqref{eq:I2} bounds $Y$
from below, while $u_i p+U m\le1$ gives the signed estimate
\begin{equation}\label{eq:yminor}
                    y\ge p-(1-u_i p)/U .
\end{equation}
In \eqref{eq:I2} we can always use $zY\le r$ and, on the favourable
side, $zY\le0$. A zero lower bound for $Y=\max(0,y)$ does not imply
$y\ge0$. Only a positive lower bound for $Y$ forces $y=Y$; otherwise
a substitution into the opposite minor requires separate sign information.
The coefficient $C-2p+Y\ge0$ permits use of $\hi a$.
The final opposite product uses strictly positive lower bounds on both
primaries and both signed fourth entries. Alternatively
\code{coupled_I2_beats} tests a positive linear combination of $p,y$
against one, using the mate's bounds as coefficients. Each of the last
two lower bounds is affine in $p$ with fixed endpoint data. Check both
ends of the full interval or both ends of each of two pieces with a
shared cut, using one bound per piece. The cut need not be their crossing.

\subsection{A homogeneous near-axis test}\label{sec:axis}
Let $M$ bound the larger transverse coordinate $b$ and $M\le1/8$.
The case $b=0$ was settled geometrically. Otherwise $c\ge1-M$ by
\eqref{eq:retained}, so $T\ge T_0=1-3M$; support gives $p\ge1-3M$
for all four rows on $k$ and one transverse axis with either fourth sign.
Set $f=M/T_0$, $g=3M$. We use two possibly different transverse axes:
$X$ with larger point coordinate and $H$ with larger witness coefficient.

On $H$ let the two witness coefficients be $V\ge V'$ (so $V$ is on $H$)
and let $E=(1-p)+(1-p')$ for the two signs there.
By \eqref{eq:yminor}, $py'+p'y\le1$ and $pp'\ge1-E$,
\begin{align}
 U&\ge2(U+V)pp'-(p+p'),\nonumber\\
 \D+V-V'&\le[2(U+V)-1]E,\qquad
                         E\ge\D/L .\label{eq:Elower}
\end{align}
The last implication uses $2(U+V)-1\le L+V-V'$ and $\D<L$.
No sign on the fourth entries was needed for this lower bound.

On $X$ let $e$ be an absolute excess bound, initially $C-2$.
By \eqref{eq:I2} with $c-b-2a>0$, the required fourth contribution is
at least $b-ae\ge b(1-e)$. If $l=(1-e)/2>0$, we obtain
\begin{align*}
 y_f&\ge l,\qquad d(1-y_f)+r y_f\le be,\\
 r/b&\le R=\min(1,e/l),\quad
 y_o\ge j_0=(1-e)/(2+R),\quad p_f,p_o\ge P_0=1-\min(g,f(e+R)).
\end{align*}
Here the budget and primary estimates use \eqref{eq:paired} with $D=ae$:
for the opposite sign $T(1-p_o)\le ae+r$, and for the favourable sign
$T(1-p_f)\le ae$. The division was by the actual $b>0$, not its bound.
The opposite minor now bounds both $y$'s above by
$H_f=\min(1,1/P_0-j_0)$. If $H_f<l$ we are done.
If $j_0,P_0>\tau$ and $H_f<1-\tau$, each positive excess requires
eligibility: otherwise $p,y$ would both have to exceed $1-\tau$.
Also $m\ge p-y$, so $t(v)\ge\min(j_0,P_0-H_f)$ when that minimum is
positive. Use the reciprocal weight at the larger of this lower bound
and $\tau$ as $q_X$, giving $e_v\le q_X\D$. Intersect $e$ with
$q_X\hi\D$ and retain the best ratio. The four passes in
\code{weighted_axis} use only implications from preceding bounds.

On $H$ assume $1-p,1-p'\le g$. By \eqref{eq:yminor} both signed values
are at least
\[
 h_0=\max\{-1,\tfrac12-g(1+1/\lo U)\},
\]
since $(U+V-1)/U\ge1/2$. For $h_0>\tau$ the opposite minor gives
$H_0=\min(1,1/(1-g)-h_0)$ as upper bound; reject if $H_0<h_0$.
If $H_0<1-\tau$, obtain $q_H$ as before from
$\min(h_0,1-g-H_0)$ and intersect the absolute bound $e_H=C-2$
with $q_H\hi\D$. Without these conditions keep the absolute bound.

To see how the two axes interact, on $H$ the signed difference of the
transverse point coordinates may be $-d$. From \eqref{eq:I1} each
primary deficit times $T$ is at most $M e_H+d(1-h_0)+r$,
even if the signed fourth entry is negative. On $X$ we have the
\emph{single} budget $d(1-H_f)+rl\le Me$. Thus $g$ may be decreased to
\[
 f\left[e_H+e\max\left\{\frac{1-h_0}{1-H_f},\frac1l\right\}\right]
\]
if this improves it. With both ratios available, sum the two deficits
on $H$. The fourth contributions cancel up to $r(H_0-h_0)$, so
\begin{equation}\label{eq:Eupper}
 \frac{E}{\D}\le
 f\left[2q_H+q_X\max\left\{\frac{2(1-h_0)}{1-H_f},
                                   \frac{H_0-h_0}{l}\right\}\right].
\end{equation}
Only strictly positive denominators are used. The program makes at most
six improving passes on $H$. A strict upper bound in \eqref{eq:Eupper}
times $\hi L$ below one contradicts \eqref{eq:Elower}. This is a
box-dependent test, not a blanket rejection at radius $1/8$. It never
divides by a numerical lower bound on $\D$.

\begin{remark}[An explicit radius]
To illustrate the homogeneous estimate without interval iteration, take
$M\le1/64$ if $U\ge1/2$ and $M\le1/256$ otherwise. Then $f\le1/61$,
$p,p'\ge P_0=61/64$ and on $H$ we may take $h_0=23/64$ (use
$U\ge\tau$ in the second case). Hence $H_0=1/P_0-h_0$ and
$m\ge P_0-H_0>1/4$ for both signs. Thus $q_H=2$ suffices.
By \eqref{eq:Elower}, $\D/L\le E\le3/32$, so $\D<21/100$.
For the ranges in the table, \eqref{eq:bins} gives the indicated
absolute bound $e$ and ratio $q_X$ on eligible rows. On $X$,
$y_f\ge(1-e)/2$, $y_o\ge(1-e)/3\ge5/24$.
An ineligible positive excess would force $y>1-\tau$ and contradict
$P_0(1-\tau+5/24)>1$ by the opposite minor. Hence $q_X$ applies.
Substitution of $H_f=1/P_0-(1-e)/3$ into \eqref{eq:Eupper} gives
\[
 \begin{array}{c|ccc}
 \D & e&q_X&\text{upper bound for }E/\D\\ \hline
 (0,1/16]&3/16&4&17602/39589\\
 (1/16,1/8]&5/16&3&26725/64294\\
 (1/8,21/100)&3/8&2&9367/28426
 \end{array}
\]
Each entry in the last column is smaller than $1/(2+\D)$ throughout
its range. This excludes these neighborhoods analytically.
\end{remark}

\subsection{The square-centre neighborhood}
\begin{lemma}\label{lem:square}
In the sorted order, $a\le1/32$ and $b\ge31/32$ exclude a tuple in 2A.
\end{lemma}
\begin{proof}
Absorb $u_3r$ into $u_j a$ to get $b(1+\D)\le1$, so $\D\le1/31$.
For both signs on $c,b$, \eqref{eq:common} gives
$y\ge(1-a-s)/(b+r)\ge30/33$. Call a row good here if
$\ell\le2+4\D$. A bad row has $t<\tau$ by \eqref{eq:bins}, with two
large entries including $y$. The other must be on $c$ or $b$, since
$\tau(c+b)+a+r<1$. Hence $n\le\tau$.

By Lemma~\ref{lem:dominance}, $s>a$, and here $d>r$.
A good favourable row gives $\gamma+r\le4a\D$. Further,
$s-a=h-\gamma\ge(b-4a)\D$ by \eqref{eq:h}. From \eqref{eq:paired},
\[
 p_f\ge1-\frac{4a}{b-4a},\qquad
 p_o\ge1-\frac{8a}{b-4a}\quad\text{if the opposite row is good}.
\]
A bad favourable row gives $\gamma+r\le a\tau$ by
\eqref{eq:common}. Thus always $r\le\max(\tau,4/31)a$.
Any bad row must have $p>1-\tau$, since $p\le\tau$ would imply
$1\le\tau a+b+\tau s+r<1$ by $b\le1-s$ and $s>a$.
Finally with bad favourable and good opposite, \eqref{eq:alternate}
gives
\[
 p_o\ge\frac{1-b-r-4a\D}{s+a}
       \ge\frac{1-\tau-4/31}{2}.
\]
Use $1-b\ge s>a$, including $s>0$ when $a=0$.
In the all-good case the sum of the primary bounds is at least
$2-12/27$; in the mixed and all-bad cases it is at least
$(1-\tau)+(1-\tau-4/31)/2$. Either sum times $30/33$ exceeds one,
contradicting the opposite minor.
\end{proof}

\section{Exclusion by projected normals}\label{sec:projection}
We now describe how an eight-dimensional box for $(u,x)$ can be
discarded without subdividing the blockers as independent variables.
The tests in this section do not require a sorted transverse pair unless
explicitly stated. A test with unmet hypotheses is skipped; success of
any one test suffices. Endpoints enclosing the true variables can always
be used in place of exact data in a necessary inequality, provided the
left side of a lower constraint is enlarged and its right side decreased.

\subsection{Box contraction and elementary cuts}
Two passes in \code{tighten_and_prune_FE_UPWARD} intersect the witness
intervals with their order, the sum bounds $2\le L\le3$ and $u_2\ge\tau$.
For example $u_0\ge2-\hi u_1-\hi u_2$. Intersect the $x_3$ interval
with $|x_3|\le\min(\hi a,\hi a+\hi c-1)$ and raise the first three
lower endpoints to at least $\lo r$. A positive $\lo u_i$, $i<3$,
allows $x_i\le(1-\sum_{j\ne i}\lo{(u_j x_j)})/\lo u_i$ whenever the
numerator is nonnegative; a negative numerator is impossible.
In addition to the direct interval dot product, charge any positive slack
$2-\sum_{i<3}\lo u_i$ at $\min_{i<3}\lo x_i$ in the lower bound for
$u\cdot x$. The face $L=2$ belongs to Regime 1; no positive cutoff
is imposed on $\D$.

If $k$ is certainly largest and $\lo b>0$, \eqref{eq:support}--\eqref{eq:h}
sharpen the witness upper bound by
\[
 b\D\le\min\{(1-U)h,\ 1-a-b-U(c-b)-u_3 x_3\}.
\]
Use lower endpoints for the two transverse coordinates: $a+(1-U)b$
is nondecreasing in both, and $c-b\ge0$ permits using $\lo U$.
The collar of the deleted endpoint is justified in
Lemma~\ref{lem:collar} below; its retained points cannot be in 2A.
The other neighborhood tests were proved in Section~\ref{sec:weighted}.

For any primary axis, $S=a+b+r<1$ forces $p\ge1-S>0$ by support.
If also $v_i\le1-p$ then
\begin{equation}\label{eq:primary}
          p\ge 1-\frac{a+r}{1-b}\qquad(b<1).
\end{equation}
For $c\ge b>0$, $cp+bq\ge1-a-r$ and $p\le1$ give
$p+q\ge1+(1-a-r-c)/b$. One may weaken this lower bound to one
when the numerator is positive. Since $y\ge p+q$, multiplying positive
lower bounds for opposite signs tests their minor (test 4).

For a fixed $p\ge0$, charge $zy\le R$ separately in \eqref{eq:common},
initially $R=r$. Maximizing the remaining minimum of
\eqref{eq:I1} and \eqref{eq:I2} at $z=0$ occurs at $Y=1$ for $b\ge a$
and at $Y=p/2$ for $b\le a$. The two necessary estimates, respectively,
are
\begin{align}
 1&\le b+(C-1)a+(c-b-a)p+R,\label{eq:fixed1}\\
 1&\le Ca+(c-b/2-3a/2)p+R.\label{eq:fixed2}
\end{align}
If the order is uncertain take the weaker primary bound.
Here $C\ge2$, so the coefficients $C-1-p,C-3p/2$ of $a$ are
nonnegative. Use $\hi b$ for $b(1-p)$, $\lo b$ for $-bp/2$ and
divide only when the relevant denominator is strictly positive.
In 4A use \eqref{eq:yminor}; once $y_f\ge0$ is proved one may replace
$R$ on the favourable side by $-\lo r\,\lo y_f$ and repeat.
For 4B the guards $c\ge a+b$, $a+b<1/2$, $d>0$, $2d>D+r$
give positive primaries and the sorted case of
Lemma~\ref{lem:dominance}. Thus $r\le r_A$ and \eqref{eq:paired} gives
the lower bounds $1-D/(\lo d-r_A)$ and $1-(D+r_A)/(\lo d+r_A)$
when the first denominator is positive. Only positive pairs are used
to reject via the opposite minor.

\subsection{Six normals and three-row minors}
Use the four rows with labels $e_k+e_i\pm e_3,e_k+e_j\pm e_3$, and
two further rows $v,w$ blocking $e_k+e_i-e_j,e_k-e_i+e_j$.
All six labels survive the deletion. Assume $S<1$; write $A_0=1-S$.
The last two rows satisfy
\begin{equation}\label{eq:twoextra}
               v_j-v_i\ge v_k,\qquad w_i-w_j\ge w_k .
\end{equation}
Their primaries and those of the first four are bounded below by $A_0$,
and \eqref{eq:primary} applies with the appropriate transverse coordinate.

For either signed pair estimate the two primary entries from
\eqref{eq:fixed1}--\eqref{eq:fixed2}. If both are at least
$A>1/\sqrt2$, then at least one of their signed $y$'s is at most
$1/(2A)$, else $py'+p'y>1$. Thus \emph{one} row $v^*$ has
$v^*_i\le B=1/(2A)-A\le0$. If $J$ is a previous upper bound for
the other transverse entry then
\[
 v_k^*\ge A'=\max(A,1-r-\max(0,J)x_j-Bx_i).
\]
For any of the six rows $t$ with $t_k\ge A_0$, the minor
$v_k^* t_i-v_i^* t_k\le1$ gives
\[
              t_i\le(1+BA_0)/A'
\]
for nonnegative numerator (use denominator one otherwise).
The analogous argument gives a bound on $t_j$. Insert these bounds
back into support to improve $A_0$ and the pair-specific bounds.
The program uses three passes, always deriving the special row with
the \emph{previous} transverse cap; it never assumes both signs obey $B$.
For $v,w$ use \eqref{eq:twoextra} again, together with, for example,
$v_i\ge-(1-u_i v_k)/U$.

In the order $(k,i,j)$, expansion of the determinant with $u,v,w$ gives
the lower bound
\begin{equation}\label{eq:3g}
 (u_i+u_j)v_kw_k+(u_i-u_j)(v_iw_k-v_kw_j)+U(v_iw_j-v_jw_i).
\end{equation}
Indeed only the two terms with coefficients $u_i,u_j$ have used
\eqref{eq:twoextra}. The last minor is at least $-1$. One may also
evaluate the full determinant directly by intervals.
For test 3G the derivatives in $v_j,w_i$ are $u_iw_k-Uw_i$ and
$u_jv_k-Uv_j$. If both are nonnegative throughout, reduce both
differences in \eqref{eq:twoextra} to equality; decreasing either variable
does not decrease the other derivative. The last minor then equals
$-v_kw_k-v_iw_k-v_kw_j$. If $|u_i-u_j|\le U$, the expression is
nonincreasing in $v_i,w_j$, hence minimized at their upper endpoints.
The four corners of the two primary intervals suffice by bilinearity.
Alternatively split $v_i,w_j$ into three intervals each, updating
$v_j\le(1+v_kw_j)/w_k$ and $w_i\le(1+w_kv_i)/v_k$ by the mutual
minors and testing all nine boxes.

For 3D, assume $c-x_i+r<1$, $c-x_i-r\ge0$ and the corresponding
conditions for $j$. Then $v_j>0$: otherwise support and
\eqref{eq:twoextra} give at most $c-x_i+r$. Since
$|v_3|\le C-v_k-v_j$,
\[
 1\le Cr+(x_i+x_j-r)v_j+(c-x_i-r)v_k .
\]
The two coefficients are nonnegative. First bound $v_k$ by setting
$v_j=1$, then on each of four primary slices bound $v_j$ from below
and use $v_j+v_k-C\le v_i\le1-v_k$ and the witness minor.
Do the same for $w$ and test all slice pairs. In every such partition
adjacent intervals use the same cut and the exterior endpoints are kept.

\subsection{Affine tests, signed splits and the determinant}
For the favourable sign and $c\ge b$, $p\le0$ implies
$1\le a+b-r$ by \eqref{eq:common}. When excluded, the maximum of
$\min(I_1,I_2)$ on the unit square in $(p,Y)$ occurs among
\[
 (0,0),\quad(0,1),\quad(1,0),\quad(1,1/2),\quad(1,1).
\]
This follows by cutting at $Y=p/2$. For $z=-r$, $(1,0)$ is dominated
by $(1,1)$ since $b\ge r$. These observations give the pure affine
tests, including 5G, without assuming an order from overlapping
transverse intervals.

The other tests 5F--5I use $c>a+b$, $S<1$. For a signed cut $y\le t$,
$t>0$, the valid relaxation is $0\le Y\le t$, \emph{not} $|y|\le t$.
Start even with $[-t,t]$ for the relaxed variable and bound $zY\le rt$.
In \eqref{eq:I1} use the current upper bound for $(b-a)Y$ to raise
the primary lower endpoint by division by a positive upper bound for
$c-b-a$. In \eqref{eq:I2} use the upper bound for $(c-b-2a)p$ to raise
the $Y$ lower endpoint by division by an upper bound for $a+b$.
Only positive remainders give new bounds. The replacements $a=\hi a$
in the combined expressions are safe on the actual relaxed domain since
$C-p-Y,C-2p+Y\ge0$. A positive lower bound for $Y$ proves $y=Y$;
only then is the sharper favourable contribution used. The alternating
updates are repeated at most five times per pass.

To bound $\alpha p+\beta Y$ with positive coefficients, take two
necessary inequalities $A_l p+B_lY\ge R_l$, from \eqref{eq:I1},
\eqref{eq:I2} or \eqref{eq:common} with $n\le1$. For proposed
$\lambda_l\ge0$ verify
\[
   s_0\ge\max\left\{\frac{\sum_l\lambda_l A_l}{\alpha},
                   \frac{\sum_l\lambda_l B_l}{\beta}\right\},\qquad
   s_0>0,\qquad \frac{\sum_l\lambda_l R_l}{s_0}>1 .
\]
This suffices since $p,Y\ge0$. The scale is checked upwards and the last
quotient downwards; the proposed multipliers need not be optimal.

For the two complementary transverse choices write the rows on $(i,j,k)$
as $v=(-m,n,p)$ and $w=(N,-M,P')$. The oriented determinant is
\begin{equation}\label{eq:D3}
 D_3=u_i(nP'+pM)+u_j(mP'+pN)+U(mM-nN).
\end{equation}
For 5H, $y\ge p-m$ and $n\le C-p-y$ on the favourable side give
\[
             (a+r-b)m\ge1-Ca-(c-2a-r)p .
\]
Use this only with positive denominator and remainder. Support then
gives $an\ge1-cp+bm+ry$. For 5F and 5I on a small branch $y\le t$,
use $q\le t-p$ and $an\ge1-(c-b)p-(b+z)t$. A separate valid
favourable estimate after positivity is $an\ge1-(c-b)p-bt+r\lo y$,
using $by\le bt$ and $ry\ge r\lo y$. Use also $n\le C-p-y$ and
$q\ge n+p-C$. Bound each row on four primary slices, test
\eqref{eq:D3} on every pair, and discard only if each pair is empty
or its determinant interval misses $[-1,1]$.

The alternatives are exhaustive. For one sign, either both transverse
rows are small, or one is large and can be tested against its mate by
the opposite minor or the two-constraint bound. With separate cuts
$t_+,t_-$, either one sign has two small rows or at least one row
of each sign is large. Test all cross choices, possibly using a common
lower bound for their primaries. Both sides include the cut. Trial
thresholds are not assumed to be optimal.

\subsection{Affine pair projection}
In \code{affine_pair_prune} the paired part assumes $c>a+b$, $S<1$
and positive transverse lower endpoints. Put $A=\hi a$.
For a given $Y$, \eqref{eq:I1} implies
\begin{equation}\label{eq:floor}
 p\ge F(Y)=\min_{B\in\{\lo b,\hi b\}}
 \frac{1-AC-(B-A+\hi z)Y}{\hi c-A-B}.
\end{equation}
Indeed $C-p-Y\ge0$ and for fixed $p,Y$ one endpoint $B$ gives at
least the actual right side in \eqref{eq:I1}. The denominators are
positive. For enclosure, round the numerator down and divide by the
upper or lower denominator according to its sign. The exact function is
concave as a minimum of affine functions.

At $p=1$, the right side of \eqref{eq:I1} is largest at $b=\lo b$.
This gives an interval for $Y$; further intersect the intervals allowed
by each alternative in \eqref{eq:floor} with
$(\lo u_i+\lo U)p\le1+\lo UY$, taking their union's enclosing interval.
The latter bound follows from the witness minor if $p\ge Y$ and from
$u_i p\le1$ otherwise. Use the smaller endpoint floor to bound $p$
and repeat \eqref{eq:yminor} and \eqref{eq:I2}. On a rectangle with
strictly positive $Y,Y'$, the lower bound
$F(Y)Y'+Y F'(Y')$ for $py'+yp'$ is separately concave (the prime
denotes the other row's floor). Thus four corners suffice. To lower an
upper endpoint by bisection, the two ends of the whole discarded interval
must pass this test, not just the proposed cut.

For $Y\le t$ use $m\ge p-t$ and
\begin{equation}\label{eq:n}
                an\ge1-cp+b(p-t)-zt ,
\end{equation}
since $b+z\ge0$, even for negative $y$. After dividing by $a$ and
taking the minimum over the endpoint choices of $a,b$ and the upper
$c,z$, the lower bound on $n$ is concave in $p$. Use its chord between
the primary endpoints, and an affine upper bound either $1$ or
$C-3p/2$ (average the two triple estimates). Reduce $m$ to $p-t$
only when the derivatives in \eqref{eq:D3} permit this for both rows;
for example $\partial_M D_3=u_i p+Um$ is bounded below using the
lower primary endpoint and $m\ge p-t$. The reduced row lies between
two affine graphs, hence in the hull of four endpoint rows. Downward
rounding of $m$ at endpoints is covered by the same derivative test.
Multilinearity now reduces the determinant test to all endpoint pairs.
The small/large disjunction above applies again. A further test partitions
one $Y$ interval into eight bands, clipping each cut to the previous cut
and the final endpoint. On each band a three-row test covers the low
part of the other range and the opposite minor covers its complementary
part with the same split value.

\subsection{Integer polygons and mixed minors}\label{sec:polygon}
The routine \code{polygon_prune} uses separate projections for the two
transverse axes and two signs. It requires positive transverse lower
endpoints. For each direction retained in the test it first proves $p>0$.
Indeed $p\le0$ implies $1\le a+b+r(C-2)$ by the three other coordinates.
Alternatively when $c\ge b$ use $1\le a+b+z$ or the following refinement.
Put $A=\hi a$, $t_0=\min(A,\lo b)$. Then
\begin{equation}\label{eq:blend}
            an\le A-t_0+t_0(C+m-|y|).
\end{equation}
For $n\ge0$ this follows from $a\le A,\ n\le1,\ n\le C+m-|y|$.
For $n<0$ the right side is nonnegative since $C\ge2$.
Substituting $m\ge p-y$ with $b\ge t_0$ in support gives
\[
 1\le A+t_0(C-1)+(c-b+t_0)p+(b+z-2t_0)Y .
\]
At negative $y$ the discarded contribution is $(b+z)y\le0$.
For $p\le0$ one may drop the $p$ term when $c\ge b$ and maximize over
$0\le Y\le1$. If the tests fail to force $p>0$, skip this direction.

\paragraph{Half-planes.}
For $p>0$ work in the unit square $(p,Y)$. Use \eqref{eq:I1},
\eqref{eq:I2}, \eqref{eq:blend}, the last part of \eqref{eq:common}
with $n\le1$, and the following consequences of the witness minors:
\begin{align*}
  (U+u_i)p-UY&\le1,\\
  1&\le f_0+(c-b-f_0u_j)p+(b+z+f_0u_j)Y,\qquad f_0=A/\lo u_i .
\end{align*}
The second uses $u_i n+u_jm\le1$ and $1-u_jm\ge0$, so
$an\le f_0(1-u_jm)$. In the first, lowering $U$ is also safe if
$p<Y$ since $u_i p\le1$. For $\sigma=1$ use
$u_3p+(u_i-u_3)Y\le1$ from $u_i y+u_3m\le1$ when $y>0$.
For $\sigma=-1$ use
\[
 u_3p+UY\le1,\qquad
 \lo u_3\big[1-(c-b)p-(b+z)Y\big]\le A(1-u_jY).
\]
Here $u_3 n+u_j y\le1$ and $\lo u_3 an\le A(1-u_jY)$ for $y\ge0$,
also when $n<0$. At negative $y$ the corresponding constraints at
$Y=0$ follow from $u_3p\le1$, $u_3n\le1$ and \eqref{eq:common}.
All displayed inequalities use exact variables for clarity; the
implementation enlarges each left side in the form $A_1p+A_2Y\ge R$.

For a bin with upper endpoint $h_0<1$, at most two moduli exceed $h_0$.
Use the union of three relaxations:
\begin{enumerate}
\item $n\le h_0$, hence replace $an$ in \eqref{eq:common} by $Ah_0$;
\item $p\le h_0,\ m\ge-h_0$, hence $cp+zY\ge1-A-\hi b\,h_0$;
\item $Y\le h_0,\ p-Y\le h_0$.
\end{enumerate}
For the second alternative, if $n>h_0$ and $p\le h_0$, then either
$Y\le h_0$ so $m\ge p-Y\ge-h_0$, or $|m|\le h_0$. For $y<0$
the support inequality there still follows, since $-bm+zy\le(b+z)y-bp\le0$.
If $n,p>h_0$ then $|m|,|y|\le h_0$, giving the third alternative.
The top bin needs no split. Skip a bin only if a processed relaxation
has at least its cap and at least its upper endpoint; the three
alternatives then cover every real row from the skipped bin as well.

\paragraph{Exact intersections.}
Multiply $A_1p+A_2Y\ge R$ by $2^{21}$, round both left coefficients
up to integers and the right side down. This enlarges the set because
$p,Y\ge0$. Coefficients before scaling have checked modulus $<16$;
the integers have modulus at most $2^{25}$. Intersect each independent
line pair by Cramer's rule, writing $(p,Y)=(s/d,t/d)$ with $d>0$.
The two-line determinants have modulus at most $2^{51}$, fit in signed
64-bit integers and convert exactly to binary64. Incidence
$A_1s+A_2t-Rd$ with the scaled integer coefficients has modulus
$<2^{78}$ and is computed in signed 128-bit integers.

At a multiple intersection keep the first independent active pair
in lexicographic order: an earlier first line independent of either
selected line, or an earlier second independent of the same first,
already supplies a pair. This removes no vertex. A nonempty bounded
intersection has a vertex even if it is a singleton or a segment.
There are at most 24 constraints and 24 vertices per polygon, with
capacity checks, and at most $(1+7\cdot3)24=528<640$ vertices per
direction. An empty union refutes the blocker.

\paragraph{Lifting and separation.}
Enclose the two rational coordinates of each vertex by outward division.
Use lower values for $m\ge p-Y$ and for $n$ from \eqref{eq:n} at $t=Y$.
The latter lower function is a minimum of affine functions after taking
the endpoint choices, hence concave. Write an actual projected point
as a convex combination of vertices of its polygon; the interpolated
lower values are therefore still lower bounds. Upper values $1$ for
$m,n$ are always available. This is an outer approximation; individual
lifted corners need not be feasible.

The derivatives of \eqref{eq:D3} in $M,N$ are respectively
$u_i p+Um$ and $u_jp-Un$. If these are nonnegative, one may replace
the corresponding coordinates in the \emph{other} row by their
interpolated lower bounds. For the first derivative use the lower
bound on $m$, and for the second use $n\le1$, so the signs survive the
reductions in either order. Otherwise include the upper endpoint one
as well. Make the monotonicity reduction at the actual interpolated
rows first. Each remaining coordinate between its interpolated lower
bound and one is then represented by convex mixing with the upper
corners, independently for each such coordinate. Multilinearity reduces
the lower bound for $D_3$ to a finite list of vertex pairs.

For opposite signs write $D_2(v,w)=pY'+Yp'$ only when all relevant
fourth lower endpoints are strictly positive. The code combines this
minor with $D_3$ or, for the same transverse axis, with $nY'+Yn'$.
For lower bounds $\eta_1,\eta_2$ on the two excesses over one at a
vertex pair, seek a \emph{common} $\lambda>0$ with
\[
                         \eta_1+\lambda\eta_2>0
\]
at every pair. Positive $\eta_2$ gives a lower cutoff rounded upwards;
negative $\eta_2$ gives an upper cutoff rounded downwards; zero requires
$\eta_1>0$. Accept only a nonempty open interval. Imposing a finite
upper search limit can only forgo successful tests. The resulting
positive combination contradicts the two minor bounds by multilinearity.
For equal signs one can simply test $D_3>1$.

There is also a three-row version: for $v,w$ of one sign and $t$ of
the other, combine $D_3(v,w)-1$ with
$D_2(v,t)+D_2(w,t)-2$. At each fixed pair of vertices of $v,w$
minimize the two latter terms separately over the same opposite hull.
The sum of the minima is a lower bound for any common $t$; no
coincidence of minimizers is needed.

\section{Linear programs and exhaustive subdivision}\label{sec:lp}
\subsection{A verified upper bound, not a simplex decision}
For one label $d$, let $Av\le b$ be the following system in a blocker
$v$, with coefficients depending on $u,x$ in the current box:
\[
 \begin{array}{rlr}
  \pm x\cdot v&\le\pm1 & (2)\\
  d\cdot v&\le0 & (1)\\
  \pm v_i&\le1 & (8)\\
  e\cdot v&\le C\quad(e\in\cE) & (32)\\
  \pm(u_i v_j-u_j v_i)&\le1\quad(i<j) & (12).
 \end{array}
\]
The first two inequalities use matched signs. There are 55 rows,
including \emph{all} triple constraints even for the deleted labels.
For a target vector $c_0$, any nonnegative vector $\lambda$ gives
\begin{equation}\label{eq:dual}
 c_0\cdot v\le b^T\lambda+
 h_{K_C}(c_0-A^T\lambda),\qquad
 K_C=\{v:\norm v_\infty\le1,\ \ell(v)\le C\},
\end{equation}
where $h_S(q)=\max_{v\in S}q\cdot v$. This follows by adding and
subtracting $\lambda^T Av$. Evaluate with the \emph{original interval
rows}, taking nonnegative multipliers and bounding the two terms above.
With $c_0=0$ a strictly negative upper bound proves emptiness (L0).
Negative objectives give lower bounds by negation. A failure to find
multipliers is not an exclusion.

Here is the support evaluation in \code{max_dot_K_C_FE_UPWARD}.
Sort the upper moduli of the residual decreasingly as $r_1,\ldots,r_4$.
By sign symmetry and the rearrangement inequality, maximize against
decreasing nonnegative moduli. Raise the fourth to the third and, for
$1\le C\le3$, saturate the first-three sum at $C$; these changes cannot
decrease the objective. The ordered triple $(a_1,a_2,a_3)$ lies in
$1\ge a_1\ge a_2\ge a_3\ge0$ intersected with the sum plane.
Setting two bounding inequalities to equality gives the vertices
\[
 (C/3,C/3,C/3),\quad (1,(C-1)/2,(C-1)/2),
 \qquad
 \begin{cases}
 (1,C-1,0),\ (C/2,C/2,0),&C\le2,\\
 (1,1,C-2),&C\ge2.
 \end{cases}
\]
Maximize $r_1a_1+r_2a_2+(r_3+r_4)a_3$ over this list.
The cube support $\sum r_i$ is an independent upper bound and suffices
for $C\ge3$.

For comparison runs there are also 24 possible signed boxes for two
large entries, with the other two small. They add five rows: a lower
bound on the signed sum of the two large entries and bounds in both
signs on the small entries. The residual is then bounded by interval
products on the signed box. The literals \code{0.88}, \code{1.88},
\code{2.12} represent $1-\tau$, $2-\tau-2^{-53}$ and $2+\tau+2^{-53}$,
respectively. In 2A the generic 55-row system already covers \emph{every}
blocker by \eqref{eq:bins}. The direct cuts may sharpen $\hi L$ by
support as described in Section~\ref{sec:projection}. The component
builder, coupled minor and main LP call recompute the uniform cap from
the interval sum of the three witness coordinates without this additional
sharpening. This may give a weaker bound but remains valid.
In particular the additional
box tests cannot replace the generic contradiction: a rejection must
already exclude the generic component or pair. The further conditions
on exceptional boxes can only make rejection harder. This also explains
why the extra tests following 5E do not require another sign assumption.

For a split $l\le v_j\le h$, the two originally unit right sides change
by $h-1,-l-1$. The routine \code{eval_sub} adds to \eqref{eq:dual}
\[
       \lambda_{3+2j}(h-1)+\lambda_{4+2j}(-l-1)
\]
with upward rounding, using zero-based row numbers $9,10$ for $j=3$,
and likewise for a second split coordinate if used.
The simplex, its tolerances, the box centre, a proposed corner and
temporary relaxations of the right sides only propose vectors.
Even a proposal reused from a parent box is checked again.
Coordinate bounds from \eqref{eq:dual} are intersected with the original
box; two passes of interval propagation use $d\cdot v\le0$ and
$x\cdot v=1$. In isolating $v_j$ by the latter equation divide only by
a strictly positive interval for $x_j$: a positive lower numerator
uses the upper denominator and a negative one the lower, reversed for
upper bounds.

\subsection{Pairs and disjunctions}
At level L1, for two labels test every surviving pair of component
boxes. A two-row minor or a three-row minor with $u$ whose interval
misses $[-1,1]$ excludes that pair. Intersect the three interval
Laplace expansions of a determinant, correcting signs. A sharper test
enumerates all $2^6$ corners of the two blocker rows on a coordinate
triple, enclosing the remaining linear function of the three witness
coordinates by intervals. This accounts for all $2^9$ corners.
The exclusions must have a common orientation on the corners of
each tested determinant. For the two labels in \eqref{eq:twoextra}
one may also use \eqref{eq:3g} with positive primaries.

For two opposite signs with nonnegative $(p,y),(p',y')$, fixed lower
bounds on one pair give a linear objective on the other for the minor
$py'+yp'$. Alternatively, for $\alpha\in\{1,1/2,2\}$ establish
$\alpha p+y\ge g$ separately on each side by \eqref{eq:dual}.
In a rectangle $[p_0,1]\times[y_0,1]$, $g>1+\alpha$ is impossible.
Otherwise every feasible point dominates a point of the segment
joining
\[
 \left(\max(p_0,(g-1)/\alpha),\ \max(y_0,\min(1,g-\alpha p_0))\right)
\]
and
\[
 \left(\max(p_0,\min(1,(g-y_0)/\alpha)),\ \max(y_0,g-\alpha)\right).
\]
This follows by clipping the line to the rectangle, taking the lower
left corner twice if the constraint is redundant. Downward rounding
of the endpoint coordinates only weakens the lower bound. The minor
is monotone on nonnegative pairs and bilinear on the two segments,
so test all four endpoint products. A heuristic threshold for trying
this bound is not itself a proof decision.

At L2 take the two transverse labels for each sign of the fourth
coordinate. Use separately tested thresholds $t_+,t_-$ for their
signed entries. Either both entries on one sign are at most its
threshold, or one on each sign is at least its threshold. The first
two alternatives require the corresponding same-sign pair exclusions;
the last requires all four cross pairs. Extra slices of either coordinate
use all Cartesian products of the slices. Closed alternatives overlap.
Bisection proposes cuts; neither monotonicity of numerical success nor
global optimality of a threshold is needed. Each label in
\code{CAND_DIRS} belongs to $\cD$, so testing fewer than thirty at a
node is legitimate by \eqref{eq:quantifier}.

\subsection{Exhaustion of the boxes}\label{sec:boxes}
The source calls Regimes 1, 2B, 2A by the numerical codes $1,4,3$ in
that order. Code 2 is not invoked. For $j=0,1,2$ let
$i_j=\min(3,\lfloor4u_j\rfloor)$. All ordered triples
$3\ge i_0\ge i_1\ge i_2\ge0$ occur, with
\[
 u_j\in[i_j/4,(i_j+1)/4],\qquad u_3\in[0,(i_2+1)/4].
\]
Use all sixteen masks of half intervals for the first three point
coordinates and the two signs of $x_3$. Apply the direct tests before
enqueuing. In 2A only, when the low three bits are $1,2$ or $4$, the
two remaining low coordinates are further split into four intervals
each if all $i_j\ge2$, otherwise two each. Keep both exterior endpoints,
recursively inserting each intermediate cut clamped to its two assigned
neighbors. The resulting nondecreasing sequence covers the whole
tightened interval by adjacent closed intervals, including repeated cuts.
Use every pair of subintervals and test them again before enqueuing.

For each enqueued task \code{bb_rec} performs direct tests (PR), then
tries the indicated levels of LP tests or defers them. If no exclusion
succeeds, it chooses a coordinate and computes one midpoint, reused
bit for bit in the two closed children. Round-to-nearest averaging of
the bounded, same-sign endpoints stays between them (an interval touching
zero causes no gap either). Repetition might prevent progress but
cannot lose points. The depth limits are $52,52,68$ respectively.
At the limit deferred tests are enabled and any failure is counted as
unresolved. The split coordinate, dual sensitivities, order of tests and
early returns requesting subdivision have no other effect on coverage.

Thus, inductively, a real tuple in 2A must survive into an unresolved
leaf: contraction preserves it, every successful test contradicts one
of its necessary conditions, and every remaining subdivision covers it.
For clarity, the additional special tests limited to Regime 1 or 2B
(including 3E, 4C--E, 5A--D and 6) are not premises of this implication
or of Section~\ref{sec:analytic}.

\section{Computational Verification and Scope}\label{sec:run}
\paragraph{Execution model.}
Use IEEE 754 binary64 on x86-64 with gradual underflow, dynamic directed
rounding, and no contraction, reassociation or fast-math transformations.
The proof assumes the compiler, floating-point environment and execution
implement these operations. Under \code{FE_UPWARD}, the lower product
is $-\operatorname{up}((-a)b)$ and similarly for division and addition
with the appropriate negated operands. Enclose a general product by the
four endpoint products, including sign changes. Denominator sign guards
are essential. The integer intersections in Section~\ref{sec:polygon}
do not use floating-point incidence tests.

Mode changes check the return of \code{fesetround}. Floating simplex
proposals and choices of subdivision may use \code{FE_TONEAREST};
the verified bounds use \code{FE_UPWARD}. In particular upward rounding
is restored after the dual proposal and before even the heuristic for
the two-frontier comparison. The program checks the sticky invalid,
division-by-zero and overflow flags before parallel work and in each
task. Inexact rounding is expected; underflow is not trapped. No claim
of an absence of \emph{all} IEEE status flags is intended.

\paragraph{Reproduction.}
The source in version 1.0.0, \code{code/certify_H4s_le_30.cpp}, has
SHA-256
\begin{center}
\small\texttt{3ae9dfd13e721c305e60b24d550e4a9c0cedc161f24bfadc32b7e8c96e5356e0}.
\end{center}
From the package root, for GCC 13.3.0 and Clang 18.1.3 with their
respective OpenMP runtimes, the build and full run have the form
\begin{quote}\small
\begin{verbatim}
$CXX -O2 -frounding-math -ffp-contract=off -std=c++20 -fopenmp \
    code/certify_H4s_le_30.cpp -o certify
objdump -d certify > certify.dis
grep -Eic 'fmadd|fmsub|fnmadd|fnmsub' certify.dis
OMP_NUM_THREADS=4 OMP_DYNAMIC=FALSE ./certify
\end{verbatim}
\end{quote}
Set \code{CXX} to \code{g++} or \code{clang++}. The independent Clang
run used LLVM OpenMP 18 and the GCC 14 C++ headers. The disassembly
count must print zero (no-match exit status one). This check is of the
linked executable, not transitive system libraries. Give the executable
no regime argument.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Regime&Tasks&Nodes&PR&L0&L1&L2&Leaves&Open\\
\midrule
1&240&792,068&75,923&320,229&0&2&396,154&0\\
2B&16&114,208&37,558&12,668&6,862&24&57,112&0\\
2A&510&75,134,180&37,533,314&34,021&10&0&37,567,345&0\\
\midrule
Total&766&76,040,456&37,646,795&366,918&6,872&26&38,020,611&0\\
\bottomrule
\end{tabular}
\caption{Full runs. PR counts direct exclusions; L0, L1 and L2 count
single-row, pair and disjunctive exclusions. Open means unresolved.}
\label{tab:run}
\end{table}

The recursive forest starts after the initial exclusions in
Section~\ref{sec:boxes}. Tables are immutable during parallel work;
task completion and the atomic counts are checked against
$2\,\#\mathrm{leaves}=\#\mathrm{nodes}+\#\mathrm{tasks}$.
Progress messages and elapsed times depend on scheduling.

\paragraph{Execution results.}
The two unmodified builds and a separate instrumented GCC build each
exited with status zero and gave exactly Table~\ref{tab:run}, including
the counts in each leaf category. Each used four threads, no argument,
and no dynamic adjustment of the team size. Neither the initial nor the
per-task checks detected invalid operations, division by zero or overflow.
The following are elapsed seconds, with totals formed by adding the three
reported times.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Build & Regime 1 & Regime 2B & Regime 2A & Total & FMA count\\
\midrule
GCC 13.3.0 &72.98&53.46&1668.82&1795.26&0\\
Clang 18.1.3 &42.54&40.88&2015.10&2098.52&0\\
GCC 13.3.0, MXCSR probe &77.71&70.22&3549.62&3697.55&0\\
\bottomrule
\end{tabular}
\end{center}
The independent Clang executable also had no approximate reciprocal,
reciprocal square root, square root or x87 arithmetic instructions in its
disassembly. Its floating arithmetic was scalar SSE2. The SHA-256 digests
of the unmodified executables, GCC followed by Clang, were
\begin{center}\small\ttfamily
b5bb256806ea053e547628ba19b2acb853dc29f1fa3a1e9fb074b4186ac1c598\\
5d86aac3e80a59e7bcd35afb7571ccc0bebf91ce270730d806bcdc1ab3458796.
\end{center}
Binary digests identify particular builds, not a cross-platform invariant.

\paragraph{Rounding-mode probe.}
Only in a separate copy, read MXCSR with \code{_mm_getcsr()} at each
call of \code{add_up}, \code{add_dn}, \code{mul_up}, \code{mul_dn},
\code{div_up} and \code{iv_abs_up}, and on entry to routines requiring
upward rounding. This covers the two-frontier test as well. Of
2,528,777,939,565 checks, 2,512,015,660,239 were helper checks and
16,762,279,326 entry checks. The counts were 62,208 at initialization
and 24,198,918,286, 15,531,527,973 and 2,489,047,431,098 in Regimes
1, 2B and 2A, respectively. There were zero failures of
\code{(csr & 0x6000u) == 0x4000u} (round upwards) and zero failures of
\code{(csr & 0x8040u) == 0u} (neither flush-to-zero nor
denormals-are-zero). The instrumented executable had 790
\code{stmxcsr} instructions. In a separate negative control, calling
\code{add_up} in round-to-nearest triggered the check immediately.

\paragraph{Independent checks and their limits.}
For a rational spot check of this release, take zero-based task 259 in
2A, traverse the left child first, and record the first twenty successful
\code{polygon_prune} calls at depth 44. From a separate GCC trace,
exact rational arithmetic checked the eight caps against the supplied
witness bounds and all 11,520 scaled constraints against their unscaled
forms (compare the affine slack at the four corners of the unit square).
Enumerating all independent line pairs without the duplicate filter
gave 880 polygons, 621 empty, and 1,031 vertices. The enclosures and
lifted lower bounds held, and all twenty exclusions were recovered by
combining two opposite-sign minors. For the first 64 generic dual
evaluations on this task the recomputed rational upper bounds were
enclosed, including four strictly negative results.

Additional checks of the arithmetic kernels, on instrumented copies
before the rounding-mode restoration just described, reconstructed
the exact dyadic operands, enumerated all rational polygon intersections
without duplicate suppression, and independently bounded dual residuals.
The GCC sample covered 948,934 operations, 934 polygons and 161 dual
evaluations through depth 36; the Clang sample covered 574,194 operations,
659 polygons and 111 dual evaluations through depth 44. These samples
included synthetic boundary inputs. Eleven successful polygon exclusions,
including three involving three blockers, were reconstructed over 5,861
vertex pairs. A separate depth-33 L2 leaf in 2B gave 258 dual bounds
and 234 split adjustments, 70 nonzero, all enclosing the rational values.
The restored mode concerns an attempt threshold and an exactly
representable sum $1+\alpha$, not a new acceptance inequality.
Instrumentation changes code generation. These finite checks do not
constitute independent verification of every operation or leaf.

The reproducible evidence is the source together with the argument
above and the completed run; \code{logs/certify_H4s_le_30.log} records
the GCC output, not a proof object containing every subdivision and dual
vector. The theorem is computer-assisted, not a formally verified Lean
proof. It does not assume the correctness of a simplex tolerance or the
success of any example in \code{code/diagnostic_examples.py}.

\begin{proposition}\label{prop:2a}
In Regime 2A, no point of \eqref{eq:retained} other than the separately
treated centres and vertices can satisfy \eqref{eq:quantifier}.
\end{proposition}
\begin{proof}
The inductive coverage argument in Section~\ref{sec:boxes} would put
such a point in an unresolved leaf. The 2A row of Table~\ref{tab:run}
has none.
\end{proof}

\section{The deleted endpoint and the seven perturbations}\label{sec:tilt}
We now have raw coverage at every boundary point except possibly a cube
vertex. This statement alone would not justify perturbations arbitrarily
close to those vertices. We need \emph{incident} covering labels.

\begin{lemma}[Sorted incident collar]\label{lem:collar}
Let $w_0=(1,1,1,-1)$. In a punctured neighborhood of $w_0$, every
boundary point is covered by a retained label incident with $w_0$.
\end{lemma}
\begin{proof}
Take the signs of $w_0$ and $a\ge0.76$, with $x_3=-r$. The median
step if retained, and the alternative step when $c+a-r<1$, already
use incident labels. Thus assume $r\le a\le b\le c$ and
\eqref{eq:retained}. Write
\[
 c=1-A,\quad b=1-B,\quad a=1-C_0,\quad r=1-D,\quad
 0\le A\le B\le C_0\le D .
\]
We have
$1\ge u\cdot x\ge La+u_3(c-r-a)$.
If $c-r\ge a$ this exceeds one. Otherwise $u_3\le L/3$ yields
$1\ge L(2a+c-r)/3$, hence $c-r\le2-2a$.
Thus $b+c-r\le3-2a\le2a$. Keeping both deviations $b-a,c-a$ gives
\[
 1\ge La+u_3(b+c-r-2a)\ge L(a+b+c-r)/3 .
\]
With $T=A+B+C_0-D$ this says $1\ge L(2-T)/3$.
Hence $T\ge0$ by support and $L\ge3/2$; $T\le B$ by retention.
In particular $L\le3/1.76<1.705$, so we are in Regime 1 with a
global cap $L$. Also $D\le A+B+C_0$ and $C_0>0$ off $w_0$.

Use the incident label on the two \emph{largest} coordinates $c,b$
and $-e_3$, omitting $a$. If blocked, in the notation of
\eqref{eq:common} put $g=y-p-q\ge0$ and $H=L-n$. Then
\[
 1=an+(c-b)p+(b-r)y-bg,\qquad
 p+y\le H,\quad 2p-y\le H,\quad 2y-p\le H+g .
\]
These follow from the triple caps on $(p,y,n),(p,q,n),(q,y,n)$,
respectively. Write $s=c-b,\ t=b-r$. If $s\ge t$ combine the first
two inequalities with weights $(s+2t)/3,(s-t)/3$. If $t\ge s$ combine
the first and third with weights $(t+2s)/3,(t-s)/3$;
the coefficient of $g$ is absorbed by $-bg$. Thus
\[
 1\le an+\frac H3\max(2c-b-r,c+b-2r)
   \le an+\frac{4C_0}{3}(L-n)
   \le a+\frac{4C_0}{3}(L-1)<1 .
\]
The second step uses $D\le A+B+C_0$ and $A\le B\le C_0$,
the third $a>4C_0/3$ and $n\le1$, and the last $L-1<3/4$.
The order matters: the argument does not assert a fixed omitted axis
throughout the neighborhood. Indeed, for
$P=\conv\{\pm e_i,\pm(1/2,1/2,1/2,1/2)\}$ the point
$(4/5,4/5,1,-4/5)$ belongs to $\partial K$ and $e_2$ blocks the
fixed label $(1,1,0,-1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The small-$L_*$ case was settled by the sixteen signs. Otherwise use
Lemmas~\ref{lem:centres} and~\ref{lem:retained},
Lemma~\ref{lem:six} and Propositions~\ref{prop:2b} and~\ref{prop:2a}.
They give the required raw coverage off the cube vertices. The vertex
$q_0=(1,1,1,1)$ is outside $K$ since $u\cdot q_0=L+u_3>1$.
Apart from $\pm q_0$ and $\pm w_0$, every vertex has all its incident
labels, and the median step gives an incident cover on a punctured
neighborhood. At $\pm w_0$ use Lemma~\ref{lem:collar} and symmetry.

Identify antipodal vertices and edges in the graph of $Q$.
Parity of the number of minus signs gives two classes of four vertex
pairs each; changing one coordinate gives four distinct opposite-class
neighbors. The quotient is $K_{4,4}$ and remains connected after
removing the chosen edge pair. Root a spanning tree at $[q_0]$ and
process children after their parents. For the tree edge leading to a
child $[q]$, orient the associated raw label $d$ to be incident with
$q$, omitting coordinate $k$. Replace the pair by
\[
                 \pm d_\eps,\qquad d_\eps=(1-\eps)d+\eps q ,
                 \qquad 0<\eps<1 .
\]
If $q\in K$, every support there has $v\cdot d=1-q_kv_k\ge0$ and
$v\cdot q=1$, so $d_\eps$ covers $q$ strictly. Moreover for
$\norm{x-q}_1<1$ any support at $x$ has $v\cdot q>0$ by
$\norm v_\infty\le1$. Every point there formerly covered by $d$
remains covered by this tilt. The antipodal assertion follows as well.

For precision, before each change take disjoint small neighborhoods
of all cube vertices. Those already processed are either outside $K$
with a neighborhood disjoint from $K$, or covered in a neighborhood
by a previously tilted pair. These labels will not change again.
An untilted edge cannot cover a cube vertex in $K$ since the omitted
coordinate stays on a supporting cube facet. At unprocessed vertices
all retained incident labels are still raw: an earlier tree edge had
both endpoints processed. The punctured neighborhoods therefore have
the incident covers above. At the new child they persist by the
positivity argument, and at the other unprocessed vertices they are
unchanged. On the compact boundary remainder coverage is jointly open
in point and label, by a fixed positive step at each point. A finite
subcover thus allows a common sufficiently small $\eps$ for this change.
Induction over the seven edges completes the illumination, with no
universal numerical tilt required.
\end{proof}

\section{Finite examples and limits of a second deletion}\label{sec:examples}
The accompanying Python program is diagnostic only. For each symmetric
polar hull it checks all four-row determinants (signs do not affect
their moduli), solves every independent four-row system with all
right-hand-side signs by Cramer's rule, tests feasibility, and reconstructs
all active rows at each primal vertex. A positive maximum over labels
of the minimum active dot product at every vertex suffices, because the
active set at a point is contained in that at any vertex of its minimal
face. The small fixed tilt used for these finite examples is not part of
the proof. For the example in Remark~\ref{rem:counter}, the program
maximizes over $P\cap\{v:v\cdot d\le0\}$ using retained generators
and the cut points on all crossing segments, which include every cut edge.

For example, adding $\pm(24/25,24/25,9/100,0)$ to the coordinate
generators gives $L_*=201/100$. Every polar point is a mixture with
coefficient $\lambda$ on one of these two extra points and remainder
in $B_1$. Convexity of $\ell$ shows $\ell>2$ requires
$\lambda>100/101$, hence $t<10/101<\tau$. This verifies 2B on
the whole hull, not only at the generators.

For the $\ell_p$ ball, write $q$ for the conjugate exponent.
Hadamard's determinant inequality bounds the polar determinant by the
fourth power of the Euclidean radius of the $\ell_q$ ball. For $p\le2$
an orthogonal sign matrix scaled by $4^{-1/q}$ attains the bound,
and for $p\ge2$ the coordinate frame does. In the former frame the
inverse transpose applied to an edge has absolute entries proportional
to $3,1,1,1$ (three signed summands, with squared sum twelve), with
factor $4^{-1/p}$. Duality therefore gives
\[
 L_*=\begin{cases}
 ((3^p+3)/4)^{1/p},&1\le p\le2,\\
 3^{1/p},&2\le p\le\infty .
 \end{cases}
\]
The endpoint checks give $3/2,\sqrt3,1$ at $1,2,\infty$.

Finally, rank the antipodal pairs by $h_P(d)=\max_{v\in P}v\cdot d$.
In four exact examples the first pair is $(1,1,1,0)$ up to sign
and the second belongs to the star at $[q_0]$. In the first three,
delete the first and the highest outside that star; in the fourth,
delete the top two. The respective second deletions and the values of
$\max_d\min_{v\cdot x=1,\ v\in P}v\cdot d$ at the indicated test points
for the remaining raw labels are
\begin{center}
\begin{tabular}{@{}lrl@{}}
\toprule
Second deletion & Test point $x$ & Margin \\
\midrule
$(1,1,-1,0)$ & $(51,102,-102,-16)/102$ & $-481/3468$\\
$(1,-1,0,1)$ & $(-34,63,11,-63)/63$ & $-158/1323$\\
$(1,1,0,-1)$ & $(47,47,15,-15)/47$ & $-791/2209$\\
$(1,1,0,1)$ & $(4,4,1,1)/4$ & $-1/50$\\
\bottomrule
\end{tabular}
\end{center}
The rational polar generators are given in \code{diagnostic_examples.py}.
In the fourth example the test point is in the relative interior of an edge.
Strict negativity survives sufficiently small perturbations. These
examples obstruct the two selection rules, not a bound of 28 by other
directions or other choices of pairs.

\end{document}